\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Sharp redundancy and discontinuities of binary Fano coding},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Sharp redundancy and discontinuities of binary Fano coding}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2027-01-03 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/fano-redundancy-curve-and-discontinuity}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/fano-redundancy-curve-and-discontinuity/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/fano-redundancy-curve-and-discontinuity/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: unreviewed.

\textbf{Abstract.} For the sorted binary Fano rule with the earliest minimizing cut, we determine the sharp additive constant in the largest-probability redundancy bound. The supremum is approached from above one third, where a jump
separates it from the value at one third. We give a closed formula from one quarter to one third, an exact reduction to smaller arguments between one third and one half, and classify continuity at every point from one quarter onward. We
also determine the limit at zero. The proof combines tree inequalities with reproducible, outward-rounded interval computations. The reduction still involves an unrestricted alphabet size below one quarter.

\section{1. Problem and prior work}\label{problem-and-prior-work}

For a finite vector \(p_1\ge\cdots\ge p_n>0\) of sum one, recursively cut each nonsingleton contiguous block into two nonempty lists of closest possible masses, taking the \textbf{smallest} minimizing index. Let \(\ell_i\) denote depth.
Write \[\adjustbox{max width=\linewidth}{$\displaystyle R(p)=\sum_i p_i\ell_i+\sum_i p_i\log p_i,\qquad X(t)=\sup_{n\ge2,\ p_1=t}R(p),\quad 0<t<1.$}\] A singleton has redundancy zero. Logs are binary except for \(\ln\). This is exactly Definition 1 of
\href{https://arxiv.org/abs/2607.04192v2}{K. Szewczyk, \emph{A Gallager-Type Redundancy Bound for Binary Fano Coding}, v2, 21 November 2026}. We use the version number because the indexed title can vary.

Szewczyk gives a seven-piece upper bound, exact for \(t\ge1/2\) and on \([b_2,1/3)\), and places \(\sup(R-p_1)\) between \(\sigma\) and \(4-(5/3)\log 5\). Section IX-D conjectures continuity, the value \(2-\log 3\) at a third and the left
limit \(1/2\) at a half. Our result confirms that value but refutes continuity and the proposed left limit. It answers IX-H(a),(c), gives a closed answer on the lower missing interval of (b) and a variational answer on the upper one, and
answers the limit part of (d). We retain the contiguous split recursion and the idea of correcting an inductive bound by the smallest mass. New ingredients include a spread estimate with a coupled bound along nested blocks and a reduction
of the upper missing interval to root cuts with one or two symbols on the left.

\textbf{Literature check, 3 January 2027.} Searches of web and arXiv-indexed results and alphaXiv used combinations of ``Fano coding'', ``Shannon-Fano'', ``redundancy'', ``largest probability'', ``worst case'', ``continuity'', ``Szewczyk''
and ``Krajči'', with a check against v2's references and open questions. \href{https://moser-isi.ethz.ch/docs/papers/kra-liu-mikes-smos-2015-2.pdf}{Krajči, Liu, Mikeš and Moser, \emph{Performance Analysis of Fano Coding} (2015)} give the
binary bound \(1-p_n\). \href{https://iris.univr.it/handle/11562/1074146}{\emph{On the Redundancy of D-Ary Fano Codes}} addresses existence of codes with the minimum-probability guarantee in larger arities. Gallager's and Manstetten's
Huffman results concern a different tree rule. The closest match found was Szewczyk v2. No matching solution of the stated sharp-constant or continuity questions was located. Priority is provisional given indexing delays, unpublished work
and alternate terminology. No literature result is needed as a proof premise.

\section{2. Notation and local facts}\label{notation-and-local-facts}

Put \(h(x)=-x\log x-(1-x)\log(1-x)\) with \(0\log0=0\), \(L=1-h\), and \[\adjustbox{max width=\linewidth}{$\displaystyle \sigma=1-1/\ln 2+\log(1/\ln 2),\qquad B=(1+\sigma)/2,\qquad J(x)=L(x)+1-x.$}\] For a root cut after \(k\) entries write \(t=p_1\), \(a=\sum_{i\le k}p_i\), \(v=p_k\),
\(u=p_{k+1}\), \(q=u/(1-a)\). Comparing the two neighboring cuts, using monotonicity of cumulative masses, gives the necessary and sufficient tests \[\adjustbox{max width=\linewidth}{$\displaystyle 2a-1<v,\qquad 1-2a\le u. \tag{1}$}\] At a missing neighbor the corresponding inequality is
automatic. Thus \(|2a-1|\le v\), and \(k=1\) iff \(2t+p_2\ge1\), in particular for \(t\ge1/2\) or \(n=3\). For \(n\ge3\) the right block has at least two entries, since otherwise \(a-v\ge1-a\). With children normalized to sum one, the
entropy chain rule gives \[\adjustbox{max width=\linewidth}{$\displaystyle R=L(a)+aR_L+(1-a)R_R. \tag{2}$}\] In particular \(R\ge0\). Convexity of \(L\) implies convexity of its perspective \(wL(z/w)\) on \(0\le z\le w\) by averaging the ratios with weights proportional to \(w\). We use
the same fact for \(J\).

Write \[\adjustbox{max width=\linewidth}{$\displaystyle H(t,a;r)=L(a)+aL(t/a)+(1-a)r,\qquad
 A(t,q)=\max\{(1-q)/(2-q),(t+q)/(1+q)\}.$}\] For fixed \(t,r\), \(H\) is convex in \(a\), with derivative \(1+\log((a-t)/(1-a))-r\) in the interior. Define \[\adjustbox{max width=\linewidth}{$\displaystyle f_1(t)=1-t-\tfrac12 h(2t)+\tfrac12\sigma,\quad
 f_2(t)=H(t,(1+2t)/3;B),\quad f_3(t)=L(2t)+(1-2t)J(t/(1-2t)),$}\] \[\adjustbox{max width=\linewidth}{$\displaystyle g_1(t)=L(t)+(1-t)B,\quad Q(t)=\min\{1/4,(1-2t)/t\},\quad
g_2(t)=\sup_{0<q<Q(t)}H(t,A(t,q);X(q)).$}\]

\section{3. Main Results}\label{main-results}

\subsection{C1. Sharp additive constant}\label{c1.-sharp-additive-constant}

For every source \(R(p)<p_1+C_*\), where \[\adjustbox{max width=\linewidth}{$\displaystyle C_*=\sup_p(R(p)-p_1)=5/3-\log 3+\sigma/3\approx 0.110394609964$}\] (the decimal is rounded). It is approached as \(p_1\downarrow1/3\) from above. This resolves Szewczyk's IX-H(c), which placed
\(C_*\) between \(\sigma\) and \(4-(5/3)\log 5\) (about 0.13012 bits).

\subsection{C2. The curve from one quarter onward}\label{c2.-the-curve-from-one-quarter-onward}

\href{https://arxiv.org/abs/2607.04192v2}{Szewczyk (arXiv:2607.04192v2, 21 Nov 2026)}, Theorem 2, already proves \(X=J\) on \([1/2,1)\) and \(X=f_3\) on \([b_2,1/3)\), where \(b_2\approx0.3196\) is the crossing in Lemma 10. These functions
are \(U_7\) and \(U_4\) in that paper. The same theorem gives \(f_3\) as a lower bound on all of \([1/4,1/3)\).

For IX-H(b) we add \(f_1\) and \(f_2\) and prove that the maximum of all three candidates is exact on \([1/4,b_2)\). We also establish the value at \(1/3\) conjectured in IX-D and reduce the interval \((1/3,1/2)\) to \(g_1\) and \(g_2\).
Combining these results gives

\[\adjustbox{max width=\linewidth}{$\displaystyle X(t)=\begin{cases}
\max(f_1(t),f_2(t),f_3(t))&1/4\le t<1/3,\\
2-\log 3&t=1/3,\\
\max(g_1(t),g_2(t))&1/3<t<1/2,\\
J(t)&1/2\le t<1.
\end{cases}$}\] On \((1/3,0.34]\) the maximum is \(g_1\). Elsewhere in the third branch the formula is an exact reduction involving only \(X(q)\) at \(q<1/4\). It makes no assertion of a general algorithm with a prescribed two-sided error.

\subsection{C3. Continuity and jumps}\label{c3.-continuity-and-jumps}

Among points of \([1/4,1)\), with limits taken in \((0,1)\), exactly \(1/4,1/3,1/2\) are discontinuities. More precisely, \[\adjustbox{max width=\linewidth}{$\displaystyle \begin{aligned}
 X(1/4+)&=X(1/4)=(1+2\sigma)/4,&\liminf_{t\uparrow1/4}X(t)&\ge(1+3\sigma)/4,\\
 X(1/3-)&=X(1/3)=2-\log3,&X(1/3+)&=2-\log3+\sigma/3,\\
 X(1/2+)&=X(1/2)=1/2,&X(1/2-)&=B.
\end{aligned}$}\] The three discontinuities answer IX-H(a) in the negative. They refute the continuity conjecture in IX-D, and \(B=(1+\sigma)/2>1/2\) refutes the proposed left limit at a half. We do not assert existence of the left limit at a
quarter.

\subsection{C4. Spread and the small-probability limit}\label{c4.-spread-and-the-small-probability-limit}

For every source \(R(p)\le\sigma+3.70(p_1-p_n)\), and \(\lim_{t\downarrow0}X(t)=\sigma\). This determines both limits asked for in IX-H(d), leaving the full curve below a quarter open.

\section{4. Controlling spread (certificate A1)}\label{controlling-spread-certificate-a1}

For \(0\le s<1\) write \[\adjustbox{max width=\linewidth}{$\displaystyle L((1+s)/2)=s^2\kappa(s),\qquad
\kappa(s)=\frac1{\ln2}\sum_{j\ge1}\frac{s^{2j-2}}{2j(2j-1)}.$}\] This follows by integrating the series for the derivative. Thus \(\kappa\) increases to \(1\) and \(L(a)\le(2a-1)^2\).

\subsection{4.1. Uniform and nearly uniform blocks}\label{uniform-and-nearly-uniform-blocks}

The tree splitting each length \(r\) at \(\lfloor r/2\rfloor\) is the uniform Fano tree. If \(k=\lfloor\log r\rfloor\), depths are \(k,k+1\), with \(2(r-2^k)\) long leaves. Indeed both child sizes lie between \(2^{k-1}\) and \(2^k\) and
induction gives the counts, treating size \(2^k\) as all long relative to \(k-1\). In every prefix the proportion of long leaves is at most the overall proportion. This follows by the same induction, since the left child's proportion
\(2-2^k/\lfloor r/2\rfloor\) is at most the right child's and each child's prefixes satisfy the bound locally. At \(r=1\) it is trivial. Summation by parts against decreasing probabilities therefore bounds average length by the uniform
average. Uniform redundancy \(2-2/z-\log z\) with \(z=r/2^k\) is maximized over \([1,2]\) at \(2\ln 2\), giving \(\sigma\), approached by lengths \(\lfloor2^k\,2\ln2\rfloor\).

For a block let \(W,M,m\) be its mass, first and last original entries. Stop at the highest \textbf{flat} nodes, defined by \(W(M-m)<M^2\). All leaves qualify. Write \(\eta=1-m/M\). For a flat block of size \(r\ge3\),
\(W\ge M(r-(r-1)\eta)\) implies \(\eta<1/(r-1)\) by factoring \(1-r\eta+(r-1)\eta^2\). Its tree has uniform shape. For any sub-block of size \(2j\ge4\), the left excess at cut \(j\) is at most \(j\eta M<(1-\eta)M\) since \((j+1)\eta<1\).
For size \(2j+1\ge5\) the right excess at \(j\) is positive by the same inequality and at most the middle entry by sorting. Both pass (1) scaled to the block. Sizes at most three are immediate.

For normalized entries \(z_i\) the entropy deficit from \(\log r\) is at most \(r\sum_i(z_i-1/r)^2/\ln2\) by \(\ln x\le x-1\). Bounding variance by squared half-range (compare mean-square deviation about the midrange), the stopped
contribution satisfies \[\adjustbox{max width=\linewidth}{$\displaystyle W(R_v-\sigma)\le \frac{r^2(M-m)^2}{4W\ln2}\le
\frac{M-m}{4\ln2\,[1-(r-1)\eta/r]^2}.$}\] The coefficient is at most \(9/(16\ln2)<1-\sigma\). For \(\rho=33/40\), \(b=1-\rho=7/40\), if \(\eta<b\) it is at most \(K_F=1/(4\rho^2\ln2)\). For size two use convexity of \(L(x)-\sigma\) on
\([1/2,1]\) at \(x=M/W\), to get at most \((1-\sigma)(M-m)\). If \(\eta<b\), \((2x-1)^2<(7/73)^2<\sigma\) makes this contribution negative. Singletons contribute \(-\sigma W\).

\subsection{4.2. Distributing the remaining losses}\label{distributing-the-remaining-losses}

Expand (2) down to this frontier and subtract \(\sigma\). In addition to the stopped contributions we have \(WL(a)\) at each strict ancestor, using its \textbf{local} left fraction \(a\). Distribute bounds as densities over levels
\(m<z\le M\). At fixed \(p_n<z\le p_1\), all covering blocks contain the unique adjacent pair across this level, hence form a chain. Stopped blocks charge their coefficients from Section 4.1 uniformly over their intervals.

For ancestors with \(m>\rho M\) (forest \(T\)), nonflatness gives \(M/W\le\eta<b\). All descendants above the frontier also lie in \(T\). Each child has mass at most \((2-\rho)W/2\) by (1). For \(\phi=m^2/W\) a child in \(T\) thus has
potential at least \((1+\delta)\phi\) with \(\delta=\rho/(2-\rho)\). Summing child-minus-parent inequalities over internal forest vertices gives \(\delta\sum_{\rm internal}\phi\le\sum_{\rm terminal}\phi\), since the omitted root potentials
are nonnegative. Using \(WL(a)\le\kappa(b)M^2/W\), \(M^2/W\le\rho^{-2}\phi\) internally and \(M^2/W\le M-m\) at terminals, charge \[\adjustbox{max width=\linewidth}{$\displaystyle K_T=\kappa(b)(1+1/(\rho^2\delta))$}\] on disjoint terminal intervals.

For remaining ancestors with \(M/W\ge1/2\), pair the left singleton's negative term with the split. Convexity of \(L(a)-\sigma a\) gives at most \((1-\sigma)W(2a-1)\), bounded by \((1-\sigma)\) times the gap between the first two entries.
Charge just that gap. These gaps are disjoint from one another, the frontier intervals and terminal intervals of \(T\), since the adjacent pair separates at this very split and a terminal of \(T\) has only stopped children.

\subsection{4.3. The coupled chain estimate}\label{the-coupled-chain-estimate}

At every remaining ancestor put \(q=M/W<1/2\) (local notation), \(\gamma=\min(\rho,1-q)\). We have \(m\le\gamma M\) by nonflatness. Also \[\adjustbox{max width=\linewidth}{$\displaystyle |2a-1|\le s(q)=\min(q,1-2q)\le1/3.$}\] Indeed (1) gives the \(q\) bound and a singleton left side gives
equality for \(1-2q\). Otherwise the last left entry has fraction at most \(a-q\), so \(2a-1<a-q\) and \(a<1-q\), while \(a\ge q\).

Distribute the actual loss with density \(2zWL(a)/[(1-\gamma^2)M^2]\) on \((\gamma M,M]\). Its integral is \(WL(a)\). At a fixed level, order the contributing chain from smallest block to largest and put \(x=W/z>2\), \(y=M/z=qx\ge1\). The
density at each step is at most \[\adjustbox{max width=\linewidth}{$\displaystyle S(x,q)=\frac{2}{(1-\gamma^2)x}\left(\frac{s(q)}q\right)^2\kappa(s(q)).$}\] As a function of \(q\) this increases up to \(b\) and then decreases. On \([b,1/3]\) compare
\(q\kappa'(q)/\kappa(q)\le 2q^2/[3(1-q^2)]\le1/12\) by the series with \(q(\log_e(q(2-q)))'\ge4/5\). Above \(1/3\) the numerator \((1-2q)^2\kappa(1-2q)\) decreases and \(q^3(2-q)\) increases.

Let \(D=2/(1-\rho^2)\) and \(x_c=1/(\rho b)\). Since \(\gamma y<1\), for \(x\ge x_c\) necessarily \(q\le b\) (otherwise \(xq(1-q)\ge1\)), so \(y<1/\rho\). For \(x\ge4\), solving \(xq(1-q)<1\) when \(q>b\) gives
\[\adjustbox{max width=\linewidth}{$\displaystyle y\le Y(x)=\max\{1/\rho,2/(1+\sqrt{1-4/x})\}.$}\] Thus \(q\ge1/x\) and the preceding monotonicity give the upper bound \[\adjustbox{max width=\linewidth}{$\displaystyle T(x)=\begin{cases}
2x(x-2)^2\kappa(1-2/x)/(2x-1)&2\le x\le3,\\
2x\kappa(1/x)/(2x-1)&3\le x\le1/b,\\
D\kappa(b)/x&1/b\le x\le x_c,\\
D\kappa(1/(\rho x))/x&x\ge x_c.
\end{cases}$}\] It increases to \(3\) and decreases afterwards (differentiate the rational factors). Consecutive contributing blocks need not be parent and child. The smaller is contained in a child of the larger. For their parameters
\(x,x'\) the imbalance bounds on the larger imply \[\adjustbox{max width=\linewidth}{$\displaystyle x'\ge3x/2,\quad x'\ge2x-y',\qquad q'\ge\max(1/x',2x/x'-1). \tag{3}$}\] The last inequality is essential when bounding the loss and the growth \textbf{together}.

\textbf{Case I.} A terminal interval of \(T\) in Section 4.2 covers the level (here \(T\) denotes the forest). Only its children can contribute stopped densities, bounded by \(K_F\). Every contributing chain block is a strict ancestor of
this terminal, whose mass exceeds \(z/b\). Thus \(x+y>2/b\). If \(q>b\), then \(x+y<(1+q)/(q(1-q))\le1880/231<2/b\) (maximum at an endpoint by convexity of \(1/q+2/(1-q)\)). Hence \(x_0>2/b-1/\rho>x_c\). Using (3) gives
\(x_j\ge(280+2080\cdot2^j)/231\). Adding \(K_F+K_T\) and summing \(T\) at these lower bounds gives less than \(3.697\) by A1.

\textbf{Case II.} Otherwise the stopped and paired charges total at most \(1-\sigma\). For the chain use 1,800 closed bins partitioning \([2,20]\) at shared endpoints \(z_i\) (rounded binary64 values of the equally spaced grid). For bin
\(i\) let \(V_i\) bound the sum \textbf{after} its current step. If \(l=z_i\), the next step is at least \(h=3l/2\), improved to \(\max(h,2l-Y(h))\) when \(h>4\), by monotonicity of \(Y\). Denote the resulting lower bound by \(h_i\). It
exceeds the current bin end, checked with outward rounding.

Compute \(V_i\) backwards. Include the option of a next step beyond 20 using the tail starting at \(\max(20,h_i)\). For each later bin intersected with \([h_i,\infty)\), say \([a,c]\), take \[\adjustbox{max width=\linewidth}{$\displaystyle r=\max(1/c,2l/c-1).$}\] By (3), \(S(a,\max(b,r))\)
bounds its step (discard impossible \(r\ge1/2\) or use \(T\) instead). For \(a\ge x_c\) one can discard \(r>1/(\rho a)\) and use \(T(a)\) otherwise. Add \(V_j\) for that bin and take the maximum over all options. All charges are nonnegative
so early termination is covered. The chain bound is the maximum of \(\max_{[z_i,z_{i+1}]}T+V_i\) and the tail starting at 20.

For any tail starting at \(l\ge x_c\), (3) gives lower bounds \(x_j\ge d_j=1/\rho+(l-1/\rho)2^j\). After terms \(0,\ldots,19\) bound the rest by \(D\kappa(1/(\rho d_{20}))\,2^{1-20}/(l-1/\rho)\), also used in Case I. A1 bounds Case II
including \(1-\sigma\) by less than \(3.697\). An empty chain needs no extra charge. Integrating the two cases over \((p_n,p_1]\) proves the spread bound, including a zero-length interval for a uniform source.

\section{5. A global upper bound with a minimum correction (A2)}\label{a-global-upper-bound-with-a-minimum-correction-a2}

Write \(E=\sigma+.0035\), \(B_E=(1+E)/2\), \(\beta=1.134\), \(\lambda=1.155\). All terminating decimals specifying bounds are rationals. Define \(F\) by the following rules.

\begin{itemize}
\tightlist
\item
  On \([0,.20]\) use \(E+\beta x-.195\max(0,x-.018)^2\).
\item
  Interpolate linearly from its value at \(.20\) through \((.25,.338),(.29,.352)\) to \((1/3,.432)\), excluding the last endpoint.
\item
  Use \(L(x)+(1-x)B_E\) on \([1/3,.40]\), then interpolate to \((.48,B_E)\) and stay constant up to but excluding \(.50\).
\item
  Use \(J(x)\) on \([.50,1]\).
\end{itemize}

We prove \(R+\lambda p_n\le F(t)\) for \(n\ge4\). For two entries the exact corrected value is \(P_2(x)=L(x)+\lambda(1-x)\) for \(x\ge1/2\). For three entries \(x\ge1/3\), with \(w=\max(0,(1-2x)/(1-x))\), a bound is
\[\adjustbox{max width=\linewidth}{$\displaystyle P_3(x)= L(x)+(1-x)\max(\lambda/2,L(w)+\lambda w).$}\] Indeed the normalized last entry of the pair is in \([w,1/2]\) and its corrected loss is convex. This bound equals \(J(x)\) for \(x\ge1/2\) and is at most \(1/2\) below by perspective
convexity and endpoint evaluation. Ignore undefined branches. Let \(P_{\ge3}=\max(F,P_3)\) and \(P_{\ge2}=\max(P_{\ge3},P_2)\).

Induct on \(n\) using (2). The right side has at least two entries, at least three when \(k=1\). Add to \(L(a)+(1-a)P_{\ge j}(q)\), with \(j\) that lower count, the following left terms, in order for \(k=1,2,3,\ge4\):
\[\adjustbox{max width=\linewidth}{$\displaystyle 0,\qquad aL(t/a),\qquad aL(t/a)+(a-t)L\left(\frac{\max(0,2a-1,a-2t,u)}{a-t}\right),\qquad aF(t/a)-\lambda\max(u,2a-1).$}\] For three left symbols, \(v\ge a-2t\) and \(v/(a-t)\le1/2\) explain the upper bound. For four or more, retain the
left minimum correction. These expressions upper-bound \(R+\lambda p_n\).

For \(t\le.018\), both masses are at least \(.491\), forcing both counts above three and both maxima below \(.037\) after normalization. With \(w=\max(u,2a-1)\), (1) gives \(|2a-1|\le w\le t\), hence the excess over \(F(t)\) is at most
\(w^2+(\beta-\lambda)w<0\). For \(t\ge.50\) we have \(k=1\) and \(P_{\ge3}\le1\) directly from the pieces. For \(k=1\) and \(1/3\le t\le.44\), \(q\le11/14\) and \(P_{\ge3}\le B_E\) (use \(J(11/14)<.466\) and convexity on \([.5,11/14]\)).
Then \(L(t)+(1-t)B_E\le F(t)\) by definition and monotonicity on \([.40,.44]\).

For \(.48\le t<.50\) the singleton-left bound is \(J(.48)<.522<B_E\). Otherwise put \(e=.5-t\), \(s=a-.5\), \(d=a-t=e+s\). From (1), \(2|s|\le v\le d\), hence \(2e/3\le d\le2e\) and \(|s|\le e\). Here \(d\le.04\), \(a,1-a\ge.48\),
\(q\le1/12\). The left starts with a majority. For its residual child use \(R\le1\), available by induction and the elementary small counts. Thus \[\adjustbox{max width=\linewidth}{$\displaystyle aR_L\le a+d-a h(d/a)<a+d-d\log(a/d). \tag{4}$}\] The right corrected term is at most
\((1-a)E+\beta d\). Since \(s\le d\), the overall excess over \(B_E\) is below \[\adjustbox{max width=\linewidth}{$\displaystyle d(3.16-E+9d-\log(.48/d))<0$}\] by evaluation at \(.04\) and monotonicity of the bracket.

A2 checks the remaining cases on \([.018,.48]\). The boxes start with \(t\) in each defining piece, \(a\) between \(\max(t,(1-t)/2)\) and \((1+t)/2\), \(0\le u\le t\). For \(k=1\) set \(a=t\) and check only \([.44,.48]\). Otherwise impose
\(u\le1-a\), \(u\ge1-2a\) and \[\adjustbox{max width=\linewidth}{$\displaystyle \max(u,2a-1)\le v\le \min(t,(a-t)/j)$}\] with \(j=1,2,3\) for \(k=2,3,\ge4\) respectively, together with \(a\le2t,\ a\le1-t\) for \(k=2\) and \(a\le3t,\ v\ge a-2t\) for \(k=3\). All are necessary by (1) and
sorting. Section 10 describes the affine enclosures. Every retained box is proved nonpositive after subdivision. This finishes the induction without using the subsequent curve formulas.

In particular \(R<1\) for finite sources. For \(t\ge1/2\), \(R<J(t)\) by (2), and \((t,1-t-\epsilon,\epsilon)\) approaches \(J(t)\) as \(\epsilon\downarrow0\). Thus \(X(t)=J(t)\) there.

\section{6. The ceiling, attainable values and the limit at zero}\label{the-ceiling-attainable-values-and-the-limit-at-zero}

\subsection{6.1. Near a half (B)}\label{near-a-half-b}

For \(t<.5\) we claim \(R<B\), and for \(.485\le t<.5\) the stronger \(R<B-1.30e\), \(e=.5-t\). Up to \(.479\), B checks \(\sup F<B\) and the three-symbol bound is at most \(.5\). From \(.479\) onward the \(k=1\) bound \(J(t)\) suffices by
monotonicity and comparisons at \(.479\) and \(.485\). For \(k\ge2\) use (4) and the same \(s,d\) as before. If \(e\le.0015\), then \(a\ge.4995\) and Section 4 gives \((1-a)R_R\le(1-a)\sigma+3.70d\). Thus
\[\adjustbox{max width=\linewidth}{$\displaystyle R-B+1.30e<4s^2+(.30+\sigma)e+(5.70-\sigma)d-d\log(.4995/d)
\le d(6.15+.5\sigma+9d-\log(.4995/d)).$}\] The bracket increases and is negative at \(.003\). For \(.0015\le e\le.021\) we have \(a\ge.493\), \(q\le.042/.479<.088\). Section 5 bounds the right term by \((1-a)E+\beta d\). For the ceiling, drop
\(-(1-\sigma)e\) to get the upper bound on \(R-B\) \[\adjustbox{max width=\linewidth}{$\displaystyle .507(.0035)+d(2+\beta-\sigma+9d-\log(.493/d)),\qquad .001\le d\le.042.$}\] For the slope with \(e\le.015\), \(a\ge.495\), bound \(R-B+1.30e\) by
\[\adjustbox{max width=\linewidth}{$\displaystyle .505(.0035)+4e^2+(.30+\sigma)e+d(2+\beta-\sigma-\log(.495/d)).$}\] B checks negativity on 200 intervals and on \(100\times20\) boxes with \(2e/3\le d\le2e\), respectively.

Take \((t,e)\) followed by a uniform block of mass \(.5\) with entries at most \(e\), for \(1/4\le t<1/2\). At the exact half cut, lengths from Section 4.1 give \(X(t)\ge [L(2t)+\sigma]/2\). Hence \(X(.5-)=B\).

\subsection{6.2. Lower constructions}\label{lower-constructions}

An exact half cut with any fixed normalized left source and a sufficiently long uniform right source gives \[\adjustbox{max width=\linewidth}{$\displaystyle X(q/2)\ge(X(q)+\sigma)/2. \tag{5}$}\] The uniform entries can be made smaller than the last left entry before taking the supremum.

For \(1/4\le t<1/3\) all three \(f_i\) are lower bounds.

\begin{itemize}
\tightlist
\item
  For \(f_1\) take the left entries \((t,.5-t-\epsilon,\epsilon)\) and again a uniform block of mass \(.5\) with entries at most \(\epsilon\). Let \(\epsilon\downarrow0\). The left redundancy tends to \(J(2t)\).
\item
  For \(f_2\) put \(a_0=(1+2t)/3\) and use \((t,a_0-t)\) followed by a block of mass \(1-a_0\) with normalized maximum approaching \(.5\) from below and redundancy tending to \(B\). Its first entry is less than \((1-a_0)/2=a_0-t\le t\).
  Since \(a_0\ge.5\) and \(a_0+t<1\), (1) holds.
\item
  For \(f_3\) use \((t,t)\) followed by a block of mass \(1-2t\) with normalized maximum \(t/(1-2t)\in[.5,1)\). The cut satisfies (1) since \(3t<1\). Apply the sharp construction for \(J\).
\end{itemize}

At \(t=1/3\) the vector \((1/3,1/3,1/3-\epsilon,\epsilon)\) has cut one and tends in redundancy to \(2-\log3\). Above \(1/3\) and below \(.5\), place after \(t\) a block with normalized maximum tending to \(.5\) from below and redundancy
tending to \(B\). Sorting and \(2t+u>1\) hold eventually, giving \(g_1\). For any \(0<q<Q(t)\) put \(a=A(t,q)\) and take \((t,a-t)\) followed by any block of mass \(1-a\) and normalized maximum \(q\). We have \(a<1-t\) by the cap,
\(a-t<t\), \(a-t\ge q(1-a)\), \(2a+q(1-a)\ge1\). So (1) selects cut two and taking suprema gives \(g_2\).

These constructions give \(X\ge\sigma\) throughout \([1/4,1/2)\) by \(f_1\ge1/2-t+\sigma/2\) below a third and \(g_1\ge B/2\) above. By (5) the same holds down to zero. Section 4 then squeezes \(X\) to \(\sigma\), proving C4.

\subsection{6.3. A quantitative lower estimate (C0)}\label{a-quantitative-lower-estimate-c0}

We need \(X(q)\ge\sigma+.62q\) on \(0<q<1/4\). By (5) it suffices to check \([1/8,1/4)\). Always use (5) from \(2q\) with the lower bounds just proved, including at a third. Above a third we may use also
\[\adjustbox{max width=\linewidth}{$\displaystyle H(t,(1+t)/3;\sigma),\qquad q_*=(1-2t)/(2-t),\qquad A(t,q_*)=(1+t)/3,$}\] since \(0<q_*<Q(t)\) for \(1/3<t<1/2\). Write \(P=2-\log3+\sigma/3\), \(U=(B+\sigma)/2\). These are attainable limiting lower bounds at \(1/3+\) and \(1/4-\) by
\(g_1\) and (5). The following additional constructions put \(j\) copies of \(q\) on the left and a tail of mass \(1-jq\) on the right.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lrll@{}}
\toprule\noalign{}
Range of \(q\) & \(j\) & normalized maximum in the tail & lower bound on its limiting redundancy \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([1/8,1/7)\) & 4 & \(q/(1-4q)\) & \(\max_i f_i(q/(1-4q))\) \\
\((1/7,1/6)\) & 3 & \(1/4-\) & \(U\) \\
\((1/6,1/5)\) & 3 & \(1/3+\) & \(P\) \\
\((1/5,1/4)\) & 2 & \(1/3+\) & \(P\) \\
\end{longtable}
}

In each row \((2j-1)q<1\) and \((1-2jq)/(1-jq)\le q_R\le q/(1-jq)\) for the specified maxima \(q_R\) sufficiently near their limits. In the second row the lower inequality is strict in the limit precisely because \(7q>1\), in the last
because \(5q>1\). Thus the total lower candidate is \(L(jq)+jqR_{\rm unif}(j)+(1-jq)r\) with \(r\) the last column. C0 takes the largest applicable lower bound on each interval, using halving alone wherever optional tests fail. It covers
the two ranges separated by \(1/7\) up to \(1/6\) with 120 intervals each and the rest with 300. Small enclosing intervals at \(1/7\) and \(1/6\) are separately tested by halving, at \(1/6\) using the minimum of the left \(f_3\), point
value and right \(g_1\) bounds. The resulting normalized gain \((X(q)-\sigma)/q\) exceeds \(.624\) over this base range.

\section{7. The upper interval (C)}\label{the-upper-interval-c}

\subsection{7.1. The exceptional point}\label{the-exceptional-point}

At \(t=1/3\), \(k=1\) forces \(u=1/3\), so \(q=1/2\) and \(R\le2-\log3\). For \(k=2\) one has \(4/9\le a\le2/3\), \(q\le z=(a-t)/(1-a)\). For \(q<.5\) use \(H(t,a;B)\), whose endpoints are below \(2-\log3\) by E. Otherwise \(a\ge5/9\) and
convexity bounds \(J(q)\) by the maximum of \(.5\) and \(J(z)\). The first is covered already. For the second, \(H(t,a;J(z))\) is convex by perspectives. At \(5/9\) use \(J(.5)<B\), at \(2/3\) the result equals \(2-\log3\) by \(J(1)=1\).

If \(k\ge3\), \(v\le(a-t)/2\) gives \(7/15\le a<5/9\) by (1). Thus \(q<1/4\), so \(R_R\le.338\) by monotonicity of \(F\) up to a quarter. The left starts with a majority and \(R\le H(t,a;.338)+a-t\). E checks both endpoints below
\(2-\log3\). This proves equality with Section 6.2.

\subsection{7.2. Comparison values used on boxes}\label{comparison-values-used-on-boxes}

In what follows \(1/3<t<1/2\), \(G=\max(g_1,g_2)\). The routine \texttt{lb\_\allowbreak{}max\_\allowbreak{}g1\_\allowbreak{}g2\_\allowbreak{}on} computes a lower bound for \(G\) valid over a whole parameter interval. Its baseline is \(g_1\). It also tries fixed \(q\) suggested by \(q_*\) at
the midpoint, requiring \(0<q<1/4\) and \(A(t,q)<1-t\) throughout. It can use Section 6.3 directly, or double \(q\) to \(w\in[1/8,1/4)\), use the constructions there and return via (5). At \(2w>1/3\) it may in turn try a feasible two-entry
cut with Section 6.3 or the limiting witnesses below. At a numerical enclosure overlapping a third it takes a common lower bound.

Specifically, limiting pairs \((q,r)\) usable inside an open supremum are \[\adjustbox{max width=\linewidth}{$\displaystyle  (1/2,B),\quad(1/3,P),\quad(1/5,L(2/5)+3P/5),\quad
 (1/7,L(3/7)+(3/7)L(1/3)+4U/7).$}\] The last two come from the last and second rows of Section 6.3 as the argument tends down to the left endpoint. Apply (5) any \(m\) times to obtain \((2^{-m}q,\sigma+2^{-m}(r-\sigma))\). Whenever the
transformed point is strictly inside the feasible interval, take the limit in \(H\) along those witnesses. This never assumes the limiting value at a jump equals its point value. Candidate selection affects efficiency only.

For upper estimates \texttt{ub\_\allowbreak{}Rmax\_\allowbreak{}on} takes the maximum of \(F\) and the uncorrected small-count bounds. For three entries below \(.5\) use \(L(x)+(1-x)L((1-2x)/(1-x))\) by minimizing the smaller conditional entry, and above use \(J\).
The two-entry loss is covered by \(J\). Then intersect with the spread bound and, strictly below \(.5\), the ceiling \(B\).

\subsection{7.3. One or two entries on the left}\label{one-or-two-entries-on-the-left}

If \(k=1\), the ceiling suffices for \(q<.5\). Otherwise maximize \(J\) at the endpoints of \([.5,t/(1-t)]\). Only the upper endpoint needs work. C compares \(L(t)+(1-t)J(t/(1-t))\) with the lower bound for \(G\) on 200 intervals up to
\(.495\). From \(.495\) to \(.5\) the expression is convex by perspectives and at most \(.5\) (the values at \(.495\) and \(.5\) follow from \(3-3t+2t\log t+(1-2t)\log(1-2t)\)). The balanced lower bound \([L(2t)+\sigma]/2\) is increasing
there and exceeds \(.5\) at \(.495\) by E.

If \(k=2\), \(A(t,q)\le a<1-t\) and \(q<(1-2t)/t\). For \(q\ge.25\) necessarily \(t<4/9\), \(a\ge(t+.25)/1.25\). C checks \(120\times80\) boxes in \(t,a\) with \(.25\le q\le(a-t)/(1-a)\) against \(G\). For \(q<.25\) let \(r=R_R\le.338\).
The lower endpoint of \(H(t,a;r)\) is covered by \(g_2\). For \(t\le.40\) the upper endpoint \(H(t,1-t;.338)\) is convex in \(t\) and below \(g_1(.40)\) by E at \(1/3,.40\), and \(g_1\) decreases. For \(t\ge.40\) the derivative in \(a\) is
nonpositive throughout, since \((a-t)/(1-a)\le(1-2t)/t\le.5\). These two arguments cover the entire region.

In fact for \(1/3<t\le.34\) every two-entry candidate with \(q<.25\) is below \(g_1\). We have \((1+t)/3\le a\le1-t\) by (1) and sorting. At both affine endpoints \(H(t,a;.338)\) is convex in \(t\). E checks all four corners against
\(g_1(.34)\).

\subsection{7.4. Larger cuts}\label{larger-cuts}

In fact for all \(1/4\le t<1/2\), \(k\ge3\) forces the left child to split after its first entry. If \(a\le.5\), \(2t\ge a\). Otherwise \(p_2\ge v>2a-1\) gives \(2t+p_2>2a-.5>a\). Thus with \(d=a-t\), \(\theta=v/d\) and \(r'\) the
redundancy of the normalized remaining left entries, \[\adjustbox{max width=\linewidth}{$\displaystyle R=H(t,a;R_R)+d r'. \tag{6}$}\] For \(k=3\), \(r'=L(\theta)\), \(0<\theta\le.5\). For \(k\ge4\), \(0<\theta\le1/3\). Given a lower bound \(z\le\theta\), the routine \texttt{ub\_\allowbreak{}rLR\_\allowbreak{}mode4}
bounds \(r'\) by maximizing over the following possibilities.

\begin{itemize}
\tightlist
\item
  Three remaining entries. The sorted simplex with minimum at least \(z\) has vertices the uniform triple, \(((1-z)/2,(1-z)/2,z)\) and \((1-2z,z,z)\). This follows by intersecting the sorting and minimum boundary lines. Code lengths are
  fixed at \(1,2,2\), so convexity gives the largest vertex redundancy.
\item
  Four or more. Use \(\sup_{z\le x\le1-3z} F(x)-\lambda z\), splitting at \(.5\) and on the upper part checking only \(.5,1-3z\) by convexity. Empty cases may be dropped.
\end{itemize}

For \(t>1/3\) through \(.5-2^{-14}\), C subdivides the \(t,a,u\) domains in Section 5, additionally using \(a\le(2-t)/3\) for \(k=3\) or \(a\le(3-t)/5\) for \(k\ge4\), from \(2a-1\le v\). Bound \(\theta\) below by \(\max(0,2a-1,u)/(a-t)\),
including \(a-2t\) in the maximum for \(k=3\). In the direct test compare (6), with the preceding left bound and Section 7.2 right bound, against the lower bound on \(G\). A second test is available when \(q<1/4\) and \(A(t,q)<1-t\).
Because \(a\ge A(t,q)\), it suffices that \[\adjustbox{max width=\linewidth}{$\displaystyle H(t,a;\sigma)+dr'<H(t,A(t,q);\sigma).$}\] Indeed replacing \(\sigma\) on both sides by \(X(q)\ge\sigma\) only improves the difference in favor of the right side. This cancellation does not require
\(R_R\ge\sigma\). The initial mesh uses 60 intervals up to \(.484375\), then 16 subdivisions of each octave \(2^{-j-1}\le e\le2^{-j}\), \(6\le j\le13\). Both tests together leave no unresolved box.

For \(0<e\le e_0=2^{-14}\) write \(c=d/e\), \(b_0=2/3\). Then \(2|d-e|\le v=\theta d\) implies \[\adjustbox{max width=\linewidth}{$\displaystyle 1/(1+\theta/2)\le c\le1/(1-\theta/2),\qquad .8\le c\le4/3.$}\] Compare (6) to the feasible cut \(a_2=(1+t)/3\) at \(q_*\) of Section 6.3. Its
second entry is \(b_0 e=(1-a_2)q_*\). The right terms are bounded above in (6) by \((1-a)\sigma+3.70\theta ce\) and below in the candidate by \((1-a_2)\sigma+.62b_0 e\). Also \(L(a)\le4e^2/9\), \(L(a_2)\ge0\), \(a\ge.49998\), \(a_2\le.5\).
For \(0<d<a\), \[\adjustbox{max width=\linewidth}{$\displaystyle d\log(a/d)+d(1-d/a)/\ln2\le a h(d/a)\le d\log(a/d)+d/\ln2,$}\] by \(x\le-\ln(1-x)\le x/(1-x)\). Subtract the candidate, divide by \(e\) and use \(\log(1/e)\ge14\) with \(c>b_0\). The resulting upper bound is \[\adjustbox{max width=\linewidth}{$\displaystyle \begin{aligned}
 &(c-b_0)(1-\sigma)+4e_0/9+c r'+3.70\theta c-.413\\
 &\quad +b_0\log(.75)-c\log(.49998/c)-14(c-b_0)
 +[c^2e_0/.49998-(c-b_0)]/\ln2 .
\end{aligned}$}\] Here \(.413<.62b_0\). C checks this expression is negative using 200 intervals for \(\theta\) in each mode and 20 subdivisions of the corresponding enclosing \(c\) interval. This completes the proof on \((1/3,1/2)\).

\section{8. The lower interval (D)}\label{the-lower-interval-d}

For \(1/4\le t<1/3\) put \(f=\max_i f_i\). Cut one is impossible. To bound the right child tightly, D builds an upper table for \(X\) on \([1/3,.485]\). Use 160 intervals, the upper enclosure of \(g_1\) and 100 subdivisions from zero to an
upper bound on \(Q(t)\) for \(g_2\). Evaluate \(H(t,A(t,q);r)\) using Section 7.2 for \(r\) and omit only boxes proved infeasible. At exactly \(1/3\) the \(g_1\) expression is an upper bound as well. Intersect the resulting bound with
Section 7.2. For a query straddling table bins take the maximum over every intersected bin. Outside the table use Section 7.2 below it, the slope bound up to \(.5\), and \(J\) at and above \(.5\).

\textbf{Two left entries.} Here \((1+t)/3\le a\le2t\), \(q\le z=(a-t)/(1-a)\). If \(a\ge a_0=(1+2t)/3\), use \(H(t,a;B)\) for \(q<.5\) and also to cover the endpoint \(.5\) in the convex bound for \(J\) when \(q\ge.5\). The endpoint values
in \(a\) are \(f_2\) and \(L(2t)+(1-2t)B\). D checks the latter is below \(f\) on 200 intervals. For the other endpoint \(q=z\), convexity by perspectives gives a maximum of \(H(t,a;J(z))\) at \(a_0\) or \(2t\), bounded by \(f_2\) and
\(f_3\) respectively.

If \(a<a_0\), then \(q<.5\). For \(q\ge.485\) put \(\epsilon=.5-q\). Sorting gives \[\adjustbox{max width=\linewidth}{$\displaystyle a_0-a\le\frac{2(1-t)}{3(1+q)}\epsilon\le\frac{.5}{1.485}\epsilon.$}\] On \([a,a_0]\) the absolute derivative of \(H(t,\cdot;B)\) is at most
\(B-1-\log(.485)\). Thus the possible gain is below \(.198\epsilon\), whereas the slope bound costs at least \((4/9)1.30\epsilon\) since \(1-a\ge4/9\). For \(q\le.485\), D subdivides the possible \(t,a\) with
\[\adjustbox{max width=\linewidth}{$\displaystyle \max(0,1-2a)/(1-a)\le q\le\min(.485,z)$}\] and checks \(H\) with the table bound against \(f\).

\textbf{At least three left entries.} Use (6). If \(v\ge.001\), D subdivides \(t,a,u\) with the same necessary constraints as Section 5 and the same \(\theta\) bounds as Section 7.4, adding \(.001\) to the maximum in the numerator. The
table gives the right upper bound. Both this test and the preceding two-entry test start with 40 parameter intervals.

For \(v\le.001\), \(|a-.5|\le v/2\), \(d>.1661\), \(\theta<.0061\). Set \(H_1=H(t,a;\sigma)+d\). It equals \(f_1\) at \(a=.5\). Its derivative \(2+\log((a-t)/(1-a))-\sigma\) has magnitude below one by the ratio bounds \(.331,.502\). We
claim \[\adjustbox{max width=\linewidth}{$\displaystyle d(1-r')\ge v\log(d/v).$}\] For two residual symbols this follows from \(h(\theta)\). Otherwise if their maximum is below \(.5\), use \(1-B>\theta\log(1/\theta)\) (the latter increases here and is below \(.05\)). If at least \(.5\),
the maximum is at most \(1-2\theta\), so \(r'\le\max(.5,1+2\theta-h(2\theta))\) by convexity of \(J\). Now \(h(2\theta)-2\theta\ge 2\theta(\log(1/\theta)-2)>\theta\log(1/\theta)\) since \(\log(1/\theta)>7\). This proves the claim. By
Section 4 and \(u\le v\), \[\adjustbox{max width=\linewidth}{$\displaystyle R\le f_1+v(.5+3.70-\log(d/v))<f_1.$}\] This proves C2.

\section{9. Consequences and effectiveness}\label{consequences-and-effectiveness}

\subsection{9.1. Continuity}\label{continuity}

On the closed-form pieces continuity away from endpoints is immediate. At a quarter, E selects \(f_1\) and (5) gives the stated left liminf. At a third the largest left limit is \(f_3(1/3)=2-\log3\) by E and the right limit follows from
Section 7.3. The limits at a half follow from Section 6.1 and \(J\).

For \(1/3<t<4/9\), \(Q(t)=1/4\) is fixed. On a compact neighborhood the family \(H(t,A(t,q);r)\), \(0\le q\le.25\), \(0\le r\le1\), is uniformly continuous jointly, so taking the supremum with \(r=X(q)\) preserves continuity in \(t\). For
\(4/9\le t<1/2\) we must control the moving boundary. Put \(q_c=(1-2t)/t\). Then \(A(t,q_c)=1-t\). At the boundary we show \[\adjustbox{max width=\linewidth}{$\displaystyle H(t,1-t;\min(F(q_c),\sigma+3.70q_c))<G(t). \tag{7}$}\] For \(4/9\le t\le.5-2^{-14}\) E checks this on 4,096 intervals
with Section 7.2 (even maximizing over smaller tail arguments for the upper bound). For smaller \(e=.5-t\), compare with the balanced lower bound in Section 6.1. Using \(tq_c=2e\) and the entropy estimates in Section 7.4, the boundary
expression minus that lower bound, divided by \(e\), is at most \[\adjustbox{max width=\linewidth}{$\displaystyle 4e+1-\sigma+7.40+2+1/\ln2-\log(.5/e)<0.$}\] Indeed \(a=1-t=.5+e\) has second entry \(2e\), so \(a h(2e/a)\ge2e\log(.5/(2e))\), while \(.5h(2e)\le e\log(.5/e)+e/\ln2\).

Fix such a \(t_0\). Choose \(g_1\) or an interior witness with fixed \(q\) strictly beating the left of (7) there. It remains feasible and continuous nearby. The majorant in (7) extends continuously from \(q\le.25\) by substituting
\(A(t,q)\) and \(\min(F(q),\sigma+3.70q)\) in \(H\). Thus all admissible \(q\) near \(Q(t_0)\) are beaten on a neighborhood. Shrink the neighborhood so that a fixed cutoff strictly below \(Q(t_0)\) is feasible throughout and all omitted
candidates are beaten, retaining the witness. This reduces to the fixed-domain argument and proves C3 without assuming tail continuity.

\subsection{9.2. The additive constant}\label{the-additive-constant}

On \([1/3,.34]\) the value at a third is strictly below \(g_1(1/3)\) and \(g_1(t)-t\) strictly decreases. The right limit gives \(C_*\). On \((0,1/3)\) and \([.34,.5)\), E maximizes \(F(t)-t\) on each piece (using only the left branch at
the excluded third) and proves a strict gap below \(C_*\). This covers \(n\ge4\). For \(n=3\), \(1/3\le t\le.5\), maximize the two-symbol residual at its smallest possible last entry, giving \(R-t\le L(t)+(1-t)L((1-2t)/(1-t))-t\). This
convex function has endpoints \(1-\!h(1/3)-1/3<0\) and zero. For \(t\ge.5\) use \(J(t)-t\le0\) by convexity and endpoint evaluation. A singleton also satisfies the inequality. This proves C1.

\subsection{9.3. What the open supremum permits}\label{what-the-open-supremum-permits}

For fixed \(t\) in the third branch one can replace \(X(q)\) inside \(g_2\) by its punctured upper limit. Indeed for any finite tail vector add \(\epsilon(1,1/2,\ldots,2^{1-n})\) then renormalize. Order becomes strict. At every local split
the first inequality of (1) remains strict for small \(\epsilon\) and the second becomes strict, since the added first entry in that block outweighs the sum added to all later entries. The maximum can be made to vary by using ratio \(1/3\)
instead of \(1/2\) if needed (their normalized first coordinates differ). The tree is preserved and the redundancy converges. Thus the upper limit dominates the point value. Conversely each such limit yields a limit of feasible objective
values by continuity in \(q,r\) at an interior point. The open endpoints matter.

The strict perturbation also permits rational approximation of every finite witness when the maximum is free to vary. Enumerate sorted positive rational tails, compute their trees by exact comparisons, test strict feasibility of their
maxima and approximate the objective from below. Together with \(g_1\) this gives increasing lower approximations to \(G\) on the open interval, uniformly from arbitrarily accurate approximations to \(t\) by dovetailing the strict tests. It
gives no computable convergence rate here. A uniform real-input algorithm with arbitrary two-sided error over an interval containing the jumps is impossible by continuity of computable real functions (each finite-precision output depends on
finite input information, which can be shared in a neighborhood by choosing a name with slack). We leave general two-sided computation of the variational branch open.

\section{10. Verification details}\label{verification-details}

The bundled \texttt{verification/certify\_\allowbreak{}curve.cpp} is the computational part of the proof. Run \texttt{sh\ verification/check.sh} from the package root. It needs a C++17 compiler and strict IEEE 754 binary64 arithmetic, round-to-nearest,
gradual underflow, correctly rounded basic operations including square root, ordinary nearest conversion of decimal literals, and conforming \texttt{nextafter}, \texttt{frexp} and \texttt{ldexp}. The script disables contraction and fast
math, keeps assertions enabled and deletes its temporary executable. There is no system logarithm call and no numerical library or input data to download. Trust in the compiler, hardware and correspondence of the source to the inequalities
remains. This is a computer-assisted proof, without proof-assistant formalization.

\textbf{Enclosures.} The arithmetic primitives expand each endpoint operation outward by at least one adjacent float. Multiplications and divisions take the extremes of four combinations with positive divisor. Square root is enlarged twice.
Exact powers of two are used for scaling in range. Constants for proof comparisons are formed by interval ratios or enclosed decimal literals. Rounded heuristic slopes, candidate arguments and mesh interiors are simply chosen binary
rationals. They need not optimize anything. Initial partitions share boundary values or overlap and preserve their outer ends. Recursion splits into two closed boxes sharing a midpoint. Range restrictions discard only impossible cases by
necessary inequalities. At a discontinuity the bounds on intersected pieces are combined in the conservative direction. A negative result on a padded box need apply only to the indicated branch on its true domain.

For \(x=2^j m\), \(1\le m<2\), set \(z=(m-1)/(m+1)\). The routine \texttt{ln\_\allowbreak{}m} also permits \(m=2\) and encloses \[\adjustbox{max width=\linewidth}{$\displaystyle \ln m=2z\sum_{i=0}^{16}z^{2i}/(2i+1)+r,\qquad
0\le r\le 2(1/3)^{35}/[35(1-1/9)]<2^{-56}.$}\] Use this same series for \(\ln2\), interval division and addition of \(j\) for \(\log x\), and interval evaluation for \(\sigma\). For \(\kappa\) the first 16 terms in Section 4 suffice with the
unscaled remainder bounded by \(.34^{32}/[34\cdot33(1-.34^2)]<2^{-47}\) on the checked range. Entropy is evaluated at the interval ends and at its interior maximum if present, with exact endpoint conventions. The same principle for convex
\(J\) uses its minimum at \(2/3\). Ratios known a priori to be probabilities are intersected with their possible domains.

\textbf{Affine tests in A2.} On any child interval \(I\), choose a slope \(s\) and bound the intercept of an upper line by \(\sup_I(P(x)-sx)\), taking every relevant piece. For linear or convex pieces use endpoints, for the concave
quadratic also include the stationary point if in range. This applies to \(F,P_2,P_3\), whose individual three-symbol branches are convex by perspectives. An upper line \(sx+c\) contributes \(st+ca\) on the left or \(su+c(1-a)\) on the
right. For the parent subtract a lower line from \texttt{lower\_\allowbreak{}affine\_\allowbreak{}on\_\allowbreak{}piece}, obtained by a secant through lower endpoint estimates on the concave quadratic, a tangent on the convex entropy piece, or linear interpolation elsewhere.
For uncertain slope in \([l,h]\) at anchor \(x_0\), using slope \(s\) costs at most \(\max(|s-l|,|h-s|)\max|x-x_0|\), deducted from the lower intercept. Tiny concave intervals may use a constant endpoint minimum.

With one or at least four entries on the left the residual has a convex loss plus affine terms, bounded at coordinate endpoints. For the latter case use the better of the penalties \(\lambda u\) and \(\lambda(2a-1)\) when \(a\ge1/2\),
otherwise just \(\lambda u\). The other modes directly enclose their left term, using that \(L\) decreases on \([0,1/2]\) for the conditional last entry, and subtract the minimum lower line. Failed tests subdivide until proved or a fixed
depth limit is reached, which reports failure. C and D similarly use interval evaluation of the displayed candidates with the alternatives in Sections 7--8.

\textbf{Reproduction record.} The table gives conservatively rounded bounds from a successful run. Counts include tested parent boxes. They may change with harmless choices of subdivisions. Decisions use the internal interval endpoints
before formatting.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Test & Result \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A1, total density & Case I below 3.69602, Case II below 3.69646 \\
A2, induction & 5,806 boxes, largest certified excess below \(-6.7\cdot10^{-8}\) \\
B, ceiling and slope & both large-\(e\) excesses below \(-.0033\) \\
C0, gain per unit & above \(.6247\) \\
C, larger cuts & 12,823 boxes, largest certified excess below \(-2.9\cdot10^{-8}\), scaled tail below \(-.47\) \\
D, two and larger cuts & 528 and 3,039 adaptive boxes, excesses below \(-.000068\) and \(-.000018\) \\
E, moving boundary & excess below \(-.00025\) on the compact grid, endpoint and constant assertions passed \\
\end{longtable}
}

The executable checks the finite inequalities. The recursions, coverage reductions, limiting constructions and deductions from them are the analytic parts of the proof.

\end{document}